\documentclass[11pt,a4paper,oneside,reqno]{amsart}
\usepackage[hmargin=1.0in,vmargin=0.88in,includehead,headsep=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,mathtools,amssymb}
\usepackage{xcolor}
\definecolor{ink}{RGB}{24,56,94}
\usepackage[colorlinks=true,urlcolor=ink,citecolor=ink,linkcolor=ink,
pdftitle={Halperin’s conjecture for fibrations with arbitrary monodromy},
pdfauthor={Adam Henriksson}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{cor}[theorem]{Corollary}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\m}{\mathfrak m}
\newcommand{\bA}{\mathcal A}
\newcommand{\bM}{\mathcal M}
\newcommand{\red}{{\rm red}}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\@setauthors}{\MakeUppercase{\authors}}{\normalsize\authors}{}{}
\makeatother
\title[Halperin's conjecture for fibrations with arbitrary monodromy]{Halperin's conjecture for fibrations\\
with arbitrary monodromy}
\author{Adam Henriksson}
\date{25 December 2026}
\begin{document}
\begin{abstract}
Let \(X\to E\to B\) be a Serre fibration over a path-connected base,
where \(X\) is simply connected and rationally elliptic, with positive Euler
characteristic. We prove that the rational cohomology Serre spectral
sequence collapses at \(E_2\) for arbitrary monodromy and every rational
local system pulled back from \(B\). For \(B\) simply connected and
constant coefficients this gives Halperin's conjecture. We use the
identity of \(H^i(X;\Q)\) as a class with coefficients in the dual
local system. In the algebraic part we extend Ma's argument for
negative weights to nilpotent derivations of weight zero.
We give an example with infinite monodromy in which
the fibre has the homotopy type of a four-cell complex.
Over a finite field \(k\) of characteristic \(p\) we prove collapse
when \(H^*(X;k)\) is a weighted Artinian complete intersection
concentrated in even degrees and \(\dim_k H^*(X;k)<p\).
For each prime \(p\) we give an example with \(\dim_k H^*(X;k)=p\)
and \(d_3\ne0\) over a simply connected finite three-dimensional
CW complex.
We present a computer-assisted proof, verified in Lean. The results have not
been independently reviewed.
\end{abstract}
\maketitle

\section{Introduction}\label{coefficient}

Let \(\pi\colon E\to B\) be a Serre fibration over a path-connected base,
\(b_0\in B\) and \(X=\pi^{-1}(b_0)\). Suppose that \(X\) is path connected.
We use singular cohomology. For a field \(k\) put \(A^i=H^i(X;k)\),
\(A=\bigoplus_i A^i\), and denote by \(\bA^i\) the local system on \(B\)
whose value at \(b\) is \(H^i(\pi^{-1}(b);k)\). Write
\(\bA=\bigoplus_i\bA^i\).

With constant coefficients in \(k\) the term \(E_2^{0,i}\)
consists of the elements of \(A^i\) fixed by the monodromy.
It can be zero even when \(A^i\) is nonzero.
For example, the action on \(H^2(X;\Q)\) in Section~\ref{example} is
generated by a matrix with eigenvalues \(3+2\sqrt2\) and \(3-2\sqrt2\).
Here \(H^2(X;\Q)\) has dimension two and \(E_2^{0,2}=0\).
But \(E_2^{0,2}((\bA^2)^\vee)\) contains
the identity map of \(H^2(X;\Q)\), since it commutes with the action. We use this observation
in each degree.

A \emph{weighted Artinian complete intersection} over \(k\) is a
finite-dimensional commutative graded \(k\)-algebra with a presentation
\[
k[x_1,\ldots,x_n]/(f_1,\ldots,f_n),
\]
where the variables have positive integral weights and the \(f_i\)
form a homogeneous regular sequence. For cohomology the weights are
the cohomological degrees.

\begin{theorem}\label{top}
Suppose \(A=H^*(X;\Q)\) is a weighted Artinian complete intersection
concentrated in even degrees. For every rational local system \(\bM\)
on \(B\), the cohomology spectral sequence
\[
E_2^{a,b}(\bM)\cong H^a(B;\bM\otimes\bA^b)
 \quad\Longrightarrow\quad H^{a+b}(E;\pi^*\bM)
\]
collapses at \(E_2\). In particular this holds if \(X\) is simply connected
and rationally elliptic with positive Euler characteristic.
\end{theorem}

A simply connected space \(X\) is rationally elliptic if both
\(\bigoplus_{n\ge2}\bigl(\pi_n(X)\otimes_{\mathbb Z}\Q\bigr)\) and
\(\bigoplus_{n\ge0}H^n(X;\Q)\) are finite-dimensional. If also
\(\chi(X)>0\), we call \(X\) \emph{positively elliptic}. In this case
the description of \(H^*(X;\Q)\) follows from Halperin's structure
theorem \cite{halperin}. See also F\'elix, Halperin and Thomas
\cite[\S32]{fht}. We give a proof in Appendix~\ref{rationalapp}.

There is no restriction on the rank of \(\bM\). All differentials
\(d_r\), \(r\ge2\), vanish, so
\[
 \operatorname{gr}^a H^{a+b}(E;\pi^*\bM)
       \cong H^a(B;\bM\otimes\bA^b),\qquad
 \operatorname{im}\bigl(H^b(E;\Q)\to A^b\bigr)
       =(A^b)^{\pi_1(B,b_0)}.
\]
Thus a rational cohomology class of the fibre extends to \(E\) precisely
when monodromy fixes it. We make no assertion about a multiplicative
splitting of the filtration.

If \(B\) is simply connected, take \(\bM=\Q\). Then
\[
  E_2^{a,b}\cong H^a(B;\Q)\otimes H^b(X;\Q)
  \quad\text{and}\quad
  H^b(E;\Q)\longrightarrow H^b(X;\Q)\ \text{is onto}.
\]
In particular we recover Halperin's conjecture for fibrations of
simply connected spaces of finite rational type. The proof does
not require a finiteness hypothesis on the base or the total space.

\subsection*{Earlier work}
Thomas \cite[pp.~72--74]{thomas} recorded Halperin's conjecture in
terms of surjectivity of restriction to the fibre for rational fibrations.
For a fixed positively elliptic fibre, Meier \cite[Theorem~A]{meier}
proved that collapse for all fibrations with trivial monodromy on
rational cohomology is equivalent to the vanishing of negative
derivations of the fibre cohomology.

Aleksandrov \cite{aleksandrov} stated that a positively graded
Artinian complete intersection over \(\C\) admits no nonzero
derivations of negative weight. Chen, Liu, Yau and Zuo
\cite[p.~3, footnote~1]{clyz} pointed out a difficulty in
Aleksandrov's proof \cite[\S8]{aleksandrov}. Contracting an ideal to a subring and
extending it back need not preserve finite colength.

In our preprint of 9 December 2026 \cite[Lemma~1 and Theorem~2]{finiteimage}
we assumed this vanishing and deduced collapse with constant rational
coefficients for a positively elliptic fibre with finite cohomological
monodromy. We worked with spaces of CW type over a connected base
of finite rational type. For one weighted complete intersection we
verified the vanishing directly \mbox{\cite[\S3]{finiteimage}}.
Ma's preprint of 13 December 2026 \cite{ma} gives a proof of the
vanishing theorem by reduction to positive characteristic and
successive division.

\subsection*{The role of monodromy}
To see where finiteness of the monodromy enters, take constant rational
coefficients. Let \(A\) be finite-dimensional and concentrated in even
degrees. Assume that \(A\) has no nonzero derivations of negative degree.
Suppose first that the monodromy is trivial. If \(d_r\) is the first nonzero
differential, then for each linear functional \(\lambda\colon H^r(B;\Q)\to\Q\) the map
\[
 u\longmapsto(\lambda\otimes 1)d_r(1\otimes u)
\]
is a derivation of degree \(1-r\) on \(A\), as in
Meier \cite[Lemma~(2.5)(a)]{meier}. Since these derivations vanish
by assumption and linear functionals separate points, \(d_r\) vanishes
on the fibre classes and hence on the whole page. For finite image
we may first pull back to a CW approximation of \(B\), which preserves
the second page with local coefficients. Pass to the finite cover
corresponding to the kernel of the action. Transfer makes pullback
injective on \(E_2\), so the differentials vanish downstairs by
naturality and induction on \(r\).

For infinite image the cover has infinite degree, so this transfer
argument no longer applies. In the proof of Theorem~\ref{top} we
work on \(B\) itself. The identity classes with dual local coefficients
take the place of the fibre classes on the cover. The first assertion
of Theorem~\ref{algebra} gives the vanishing assumed above. We use
the second to obtain a left inverse commuting with monodromy.
A derivation has weight
\(t\) if it takes \(A^i\) into \(A^{i+t}\) for all \(i\).

\begin{theorem}\label{algebra}
Let \(A\) be a weighted Artinian complete intersection over a field \(k\)
of characteristic zero or over a finite field of characteristic
\(p>\dim_k A\). All \(k\)-derivations of strictly negative weight vanish.
Every nilpotent \(k\)-derivation of weight zero also vanishes, where
nilpotence refers to the underlying linear map.
\end{theorem}

Ma \cite[Main Theorems A and B]{ma} proves the first assertion,
allowing any field of characteristic \(p>\dim_k A\).
In Sections~\ref{triangular}--\ref{division} we adapt his proof to
treat both assertions. A derivation of negative weight lowers the
weight of an equation. In weight zero this fails, and the order of
the equations of equal weight matters.

\begin{cor}\label{torus}
Over \(\C\) the identity component of the graded automorphism group
of such an algebra is a torus. Here we use geometric points with their
Zariski topology and regular functions. For an algebra over \(\Q\),
every equivariant injection defined over \(\Q\) between finite-dimensional
rational representations of the graded automorphism group has an
equivariant left inverse over~\(\Q\).
\end{cor}

Papadima and P\u{a}unescu \cite[Corollary~2.6]{pp} proved the torus
assertion for tensor products of connected evenly graded Artinian
algebras, each having no negative derivations and a one-dimensional
space of derivations of degree zero. No tensor decomposition is assumed here.

\subsection{Graded automorphisms}
\begin{proof}[Proof of Corollary~\ref{torus}]
Work first over an algebraically closed field \(K\) of characteristic
zero. Let \(G\) be the group of grading-preserving automorphisms, with
regular functions generated by entries of the matrices of \(g\) and
\(g^{-1}\). Its Lie algebra consists of degree-zero derivations.
Every such derivation \(D\) is semisimple. Indeed the product of the
generalized \(\alpha\)- and \(\beta\)-eigenspaces lies in the generalized
\((\alpha+\beta)\)-eigenspace, by the iterated Leibniz rule. Acting by
the eigenvalue on each generalized eigenspace thus gives a derivation.
The difference from \(D\) is a nilpotent derivation of degree zero,
hence zero by Theorem~\ref{algebra}.

These derivations commute. For fixed \(D\), the operator
\([D,-]\) on endomorphisms is diagonalizable and preserves the
derivations of degree zero. If \([D,T]=\gamma T\) for such a derivation
\(T\) and \(\gamma\ne0\), then \(T\) shifts \(D\)-eigenvalues by
\(\gamma\). The spectrum is finite, so \(T\) is nilpotent and hence
zero by Theorem~\ref{algebra}. Choose a common
homogeneous eigenbasis \(e_i\).

We claim that \(G^\circ\) fixes the line \(Ke_i\) for each \(i\).
Consider the ratio \(r\) of two entries in the \(i\)-th column,
set equal to zero where the denominator vanishes. If \(r\) takes
infinitely many values, it generates a polynomial ring \(K[r]\)
in the ring of all functions on \(G\). Localize the latter ring
at the nonzero elements of \(K[r]\) and take a residue field.
In this field \(r\) is transcendental over \(K\) and the denominator
is nonzero. Indeed, multiplying the denominator by its reciprocal
extended by zero gives a function whose product with \(r\) is \(r\). There is a
\(K\)-derivation \(\delta\) of the field with \(\delta r=1\), by extending
\(r\) to a transcendence basis and using separability. Write \(g\)
for the image of the matrix of coordinate functions.
Differentiating \(g(xy)=g(x)g(y)\) for \(x,y\in A\) shows that
\(g^{-1}\delta(g)\) is a derivation of degree zero after extension of
scalars. The equations defining these derivations are linear, so
\(g^{-1}\delta(g)\) is diagonal in the same basis. Thus
\(\delta(ge_i)\) is a multiple of \(ge_i\). This gives \(\delta r=0\),
a contradiction. Hence each ratio takes only finitely many values.
The orbit of \(Ke_i\) is finite and its stabilizer is closed, hence
also open. This proves the claim.

In this basis the diagonal automorphisms satisfy \(z_i z_j=z_l\)
whenever the \(e_l\)-coefficient of \(e_i e_j\) is nonzero. Their
character group is obtained from the free lattice on the coordinates
by the corresponding additive relations. Write this finitely
generated abelian group as \(\mathbb Z^d\oplus F\) with \(F\) finite.
The diagonal group is then
\((K^\times)^d\times\Hom(F,K^\times)\), with the second factor finite. The identity component of the
diagonal subgroup is \(G^\circ\), since we have just shown that
\(G^\circ\) is diagonal. Choosing a basis of the free summand gives the parametrization
and its inverse by Laurent monomials, as in the description of
diagonalizable groups in Borel~\cite{borel}.

For the second assertion work over \(\overline{\Q}\). In rational
bases the representation matrices have entries polynomial over
\(\Q\) in the entries of \(g\) and \(g^{-1}\). Split by weights of the
torus and average over the finite group of components, or use the
invariant average of Section~\ref{finite}. The left inverse and
equivariance conditions on a matrix \(U\) are affine linear and
the set of solutions is Galois stable. Choose a solution having
as few nonzero entries as possible. If \(\sigma U\ne U\), then
\(U+c(\sigma U-U)\) is a solution for every \(c\in\overline{\Q}\).
Choose \(c\) to cancel an entry on which \(U\) and \(\sigma U\)
differ. No zero entry changes, a contradiction. Thus \(U\) is rational.
\end{proof}

\subsection{Local coefficients}
We describe the Serre spectral sequence \cite{serre} when each \(A^i\)
is finite-dimensional. We use homotopy lifting for every finite-dimensional
cube, including a point.

A local system \(\bM\) is a functor from the fundamental groupoid
of \(B\) to \(k\)-vector spaces. A cochain on \(E\) with coefficients
in \(\pi^*\bM\) takes its value at the first vertex of each simplex.
It belongs to \(F^a\) if it vanishes on all simplices whose projection
is a degeneracy of a simplex of dimension less than \(a\), allowing
the identity as a degeneracy. The Alexander--Whitney product, with
transport to the first vertex, respects the filtration and satisfies
the signed Leibniz rule for every pairing of local systems.

By the Eilenberg--Zilber lemma each projected simplex is uniquely
a degeneracy of a nondegenerate simplex. Thus \(F^a/F^{a+1}\) is a product
indexed by the nondegenerate
\(a\)-simplices of the base. For such a simplex \(\sigma\), take the
pullback of the singular simplicial set of \(E\) over the standard
simplex \(\Delta[a]\) by \(\sigma\). A simplex of this pullback consists
of an order map to \([a]\) and a lift of the corresponding simplex
of the base. It lies over the boundary if and only if the order map
is not onto. Thus the factor belonging to \(\sigma\) consists of
cochains on the pullback which vanish over the boundary.

On the absolute cohomology of these pullbacks, restriction to any
vertex is an isomorphism by homotopy lifting and the prism operator.
Consequently restriction to a face is also an isomorphism. The same
holds for any nonempty proper union of the codimension-one faces,
by adding one face at a time and using the exact sequence of a union.
On adding the last face the relative exact sequence reduces the
calculation to that face relative to its boundary, with a shift by one.
Repeating this gives a shift by \(a\), induced by cup product with
the relative fundamental cohomology class of \(\Delta[a]\).
Thus for initial vertex \(b\) the cohomology of this factor in total
degree \(a+i\) is
\(\bM_b\otimes H^i(\pi^{-1}(b);k)\). To see why this holds also for
infinite-dimensional \(\bM_b\), embed \(\bM_b\) as a direct summand
of a product of copies of \(k\). Cohomology commutes with products
of cochain complexes, and \(A^i\otimes -\) commutes with products
since \(A^i\) is finite-dimensional.

The first differential is the normalized cochain differential on the
base, with transport on the first face. Thus we obtain the stated
\(E_2\) formula, natural in \(\bM\). On products of bidegrees
\((a,i),(c,j)\) the sign is \((-1)^{ic}\), from moving the fibre
factor past the second base factor. The filtration is finite in each
total degree. Its stable page gives the associated graded of the
abutment, and the edge at base degree zero is restriction to the
fibres, viewed as a section of the cohomology local system.

\begin{proof}[Proof of Theorem~\ref{top}]
Induct on \(r\ge2\) simultaneously for all coefficient systems.
The vanishing of the earlier differentials identifies the \(r\)-th
pages with the second pages, compatibly with coefficient maps and
pairings. For even \(r\) parity forces \(d_r=0\). For odd \(r\ge3\)
put \(s=r-1\), with \(\bA^j=0\) for \(j<0\). For each even \(i\)
the identity of \(A^i\) commutes with monodromy and so gives a class
\[
u_i\in H^0(B;(\bA^i)^\vee\otimes\bA^i)
          =E_r^{0,i}((\bA^i)^\vee).
\]
Their differentials form a single class
\[
D=(d_ru_i)_i\in\bigoplus_i H^r(B;\Hom(\bA^i,\bA^{i-s}))
        =H^r(B;\End^{-s}(\bA)).
\]
Only finitely many fibre degrees occur. On the local system of maps
of degree \(-s\) consider the homomorphism
\begin{align*}
 \partial\colon\End^{-s}(\bA)&\longrightarrow
          \Hom^{-s}(\bA\otimes\bA,\bA),\\
 (\partial T)(x,y)&=T(xy)-T(x)y-xT(y).
\end{align*}
Here a map in the target takes \(\bA^i\otimes\bA^j\) into
\(\bA^{i+j-s}\).
We have \(H^r(\partial)D=0\). Indeed, \(u_i u_j\) represents
multiplication \(A^i\otimes A^j\to A^{i+j}\). It is also the image
of \(u_{i+j}\) by the dual multiplication on coefficients.
Differentiating these two descriptions gives the claimed equality.
The fibre degrees \(i,j\) are even, so the two product terms have
positive signs in the Leibniz rule.

On each stalk \(\ker\partial\) consists of the derivations of
weight \(-s\), hence is zero by Theorem~\ref{algebra}. This alone
does not give injectivity on cohomology with local coefficients.
But \(\partial\) commutes with every graded automorphism of \(A\)
and is a map of finite-dimensional rational representations.
Corollary~\ref{torus} supplies a left inverse commuting with
monodromy. Applying \(H^r(B;-)\) to the left inverse proves the
injectivity needed on cohomology. Thus \(d_ru_i=0\) for every \(i\).

Finally, since \(A^0=\Q\), we can regard any
\(z\in E_r^{a,i}(\bM)\) as a class in \(E_r^{a,0}(\bM\otimes\bA^i)\).
Multiply the latter class by \(u_i\) and apply evaluation on
\(\bA^i\otimes(\bA^i)^\vee\). This gives back \(z\), since \(u_i\)
is the identity. The class in row zero has no outgoing differential
and \(d_ru_i=0\), whence \(d_rz=0\). This completes the induction. The associated graded
and restriction assertions follow from convergence and the edge
description above. For the positive Euler case apply
Appendix~\ref{rationalapp}.
\end{proof}

\section{Triangular lifts and specialization}\label{triangular}

Suppose that a derivation as in Theorem~\ref{algebra} is nonzero.
We first choose the equations so that the derivative of each belongs
to the ideal generated by the preceding ones. If the field has
characteristic zero we then reduce to a finite field, keeping these
equations and the nonzero derivation.

\subsection{Choice of equations}
The assertion is immediate for \(A=k\). Otherwise write
\[
S=k[x_1,\ldots,x_n],\qquad |x_i|=w_i>0,\qquad A=S/I
\]
using a minimal homogeneous presentation. Thus \(I\subseteq\m^2\),
where \(\m=(x_1,\ldots,x_n)\). To obtain such a presentation,
eliminate variables successively from relations with nonzero linear
part. After a change of basis within a weight, homogeneity expresses
the chosen variable as a polynomial in lighter variables. Put this
relation first and substitute in the remaining equations. Permuting
a homogeneous regular sequence of positive degrees preserves
regularity, and passage to the quotient by its first member removes
one variable and one equation.

Let \(D\ne0\) have weight \(-s\) with \(s\ge0\), and suppose
that \(D\) is nilpotent if \(s=0\). Lift \(D\bar x_i\) to
homogeneous elements \(Y_i\in S\) of weight \(w_i-s\), with negative
weight interpreted as zero. The derivation \(\delta x_i=Y_i\)
preserves \(I\). It is locally nilpotent for \(s>0\) by degree.
For \(s=0\) some iterate of each \(x_i\) lies in \(I\). Every monomial
of that iterate is a product of at least two variables of total
weight \(w_i\), hence uses only lighter variables. Induction on
weight and the iterated Leibniz rule now prove local nilpotence.

Order the equations by nondecreasing weight. For \(s=0\) we
choose them successively as follows. Let \(J\) be the ideal of
the equations already chosen and \(f\) a remaining equation of
least weight \(d\). By regularity \(f\notin J\). Take the last
iterate \(y=\delta^u f\) outside \(J\), so that \(\delta y\in J\).
Since \(y\in I\) has weight \(d\), modulo \(J\) it is a linear
combination over \(k\) of the remaining equations of weight \(d\).
Replace one having nonzero coefficient by \(y\) and put it first
among the remaining equations. This preserves regularity, as we
see by moving the equation to be replaced to the end of the
sequence before making the substitution.

Write \(f_1,\ldots,f_n\) for the resulting equations, of weights
\(d_1,\ldots,d_n\). For \(s>0\) the ordering by weight alone
suffices, since \(\delta f_l\in I\) has weight less than \(d_l\).
Thus in either case
\begin{equation}\label{ordered}
 \sum_i(\partial_i f_l)Y_i=\delta f_l\in(f_1,\ldots,f_{l-1})
 \qquad(1\le l\le n).
\end{equation}

\subsection{Reduction to a finite field}
Write \(\ell=\dim_k A\). If \(k\) is finite of characteristic
\(p>\ell\), no reduction is needed. Otherwise \(k\) has characteristic
zero. Choose \(i\) with \(\bar Y_i\ne0\), extend \(\bar Y_i\) to a
homogeneous basis of \(A\), and take polynomial representatives,
using \(Y_i\) itself for this basis element. Express \(1\) and each
product of a basis element by a variable in this basis. Write each
of these congruences as a polynomial identity by expressing the
difference as a sum of multiples of the \(f_l\). Do the same for
\eqref{ordered}.

Let \(R\) be the subring of \(k\) generated over \(\mathbb Z\) by
all the coefficients just used, including those of the \(f_l,Y_i\)
and the chosen representatives, and by \(1/\ell!\). Reduce modulo
a maximal ideal of \(R\). A field finitely generated as a ring over
\(\mathbb Z\) is finite, and \(1/\ell!\in R\) ensures that its
characteristic \(p\) exceeds \(\ell\). By the identities for \(1\)
and the products, the images of the representatives still span the
quotient, by induction on the weight of a monomial.

We check that the representatives remain independent and that
the equations still form a regular sequence. Let \(H_j(d)\) denote the dimension in weight \(d\)
after the first \(j\) relations and \(H'_j(d)\) its specialization.
The multiplication sequence gives
\[
H'_j(d)=H'_{j-1}(d)-H'_{j-1}(d-d_j)+a_j(d),
\]
where \(a_j(d)\ge0\) is the nullity of multiplication by the new
relation from weight \(d-d_j\). Before specialization all these
nullities are zero. Induct on \(d\), taking dimensions in negative
degrees to be zero. At fixed \(d\) the differences
\(H'_j(d)-H_j(d)\) start at zero and increase by \(a_j(d)\), since
the lower degrees agree. The spanning bound at \(j=n\) forces
every difference and nullity to be zero. Thus the basis stays
independent, the chosen \(\bar Y_i\) is still nonzero and the
equations remain regular. We use \(k\) again for the resulting field.

\subsection{The successive quotients}
Put \(J_j=(f_1,\ldots,f_j)\) and \(B_j=S/J_j\) for \(0\le j\le n\).
Each \(B_j\) is free of rank \(\ell\) over
\[
P_j=k[t_{j+1},\ldots,t_n],\qquad t_l\longmapsto f_l.
\]
Indeed homogeneous lifts of a basis of \(A\) generate over \(P_j\)
by induction on weight and comparison of Hilbert series gives
independence. Choose finite generating sets \(G_j\) of
\(\sqrt{J_j}\), with \(G_0=\varnothing\) and
\(G_n=\{x_1,\ldots,x_n\}\). The latter choice is possible since
every variable has a power in \(I\) by finite dimensionality.
For \(j<n\) we may arrange that
\begin{equation}\label{strict}
 a\in G_j,\quad \partial_i a\ne0\quad\Longrightarrow\quad w_i<d_{j+1}.
\end{equation}
Indeed, every variable in the first \(j\) equations has weight
less than \(d_{j+1}\) since \(I\subseteq\m^2\). We can choose the
generators in these variables alone, since taking radicals
commutes with adjoining polynomial variables.

\section{The branch calculation}\label{branch}

For \(g\in S\), a power \(q\) of \(p\) and a column \(U\) of length \(n\)
over an \(S\)-algebra, write \([g,U]_q=\sum_i(\partial_i g)^qU_i\).
We take the derivatives in \(S\) before passing to any quotient.
In Section~\ref{division} we divide a column by the highest possible
power of \(f_{j+1}\) and reduce modulo \(f_{j+1}\). The following
lemma is what allows us to repeat the division. We use the gradient
identity and the Frobenius argument of Ma
\cite[Lemma~2.5, Proposition~3.1 and proof of Theorem~3.3]{ma}.
For the estimate on the coefficients we use derivations of the
integral closure. The conclusion is in \(B_j\), which can have
nilpotents.

\begin{lemma}\label{branchlemma}
There exists \(r_0\) such that every \(q=p^r\) with \(r\ge r_0\)
works simultaneously for all \(0\le j<n\). For \(h=f_{j+1}\) and
every \(U\in B_j^n\) we have
\[
 [h,U]_q=0,\quad [a,U]_q=0\quad(a\in G_j)
 \quad\Longrightarrow\quad
 [b,U]_q\in hB_j\quad(b\in G_{j+1}).
\]
\end{lemma}

\begin{proof}
Put \(t=t_{j+1}\), \(L=k(t_{j+2},\ldots,t_n)\),
\(O=(P_j)_{(t)}=L[t]_{(t)}\), \(R=B_j\otimes_{P_j}O\) and
\(T=R[1/t]\). Freeness gives \(B_j\hookrightarrow R\hookrightarrow T\)
and \(B_j\cap tR=hB_j\), by contraction in each coordinate over
\(P_j\). The reduced algebra \(T_{\red}\) is a product of fields
\(K\) of degrees at most \(\ell<p\) over \(L(t)\). In particular
each extension is separable.

Over \(T_{\red}\), for each \(b\in G_{j+1}\) we have a row identity
\begin{equation}\label{gradient}
 \nabla b=\alpha\nabla h+\sum_{a\in G_j}\lambda_a\nabla a+
                   \sum_{l>j+1}c_l\nabla f_l.
\end{equation}
Indeed the kernel of \(S\to T_{\red}\) is \(\sqrt{J_j}\) by
the injection \(B_j\hookrightarrow T\). The minimal polynomial
of the image of \(b\) over \(L(t)\) is separable, being the least
common multiple of the minimal polynomials in the field factors.
Clearing denominators gives \(F\in P_j[Z]\) with \(F(b)\in\sqrt{J_j}\)
and \(F'(b)\) a unit in \(T_{\red}\). Thus \(\nabla(F(b))\) is a
linear combination of the \(\nabla a\) for \(a\in G_j\) over
\(T_{\red}\). Differentiating the coefficients of \(F\) gives
only multiples of the \(\nabla f_l\) for \(l>j\), so solving for
\(\nabla b\) gives \eqref{gradient}.

For \(l>j+1\) extend the partial derivative with respect to \(t_l\)
to a derivation \(D_l\) of each field factor \(K\), fixing \(t\) and
the other parameters. Pairing
\eqref{gradient} with the column \((D_l x_i)_i\) gives \(c_l=D_l b\)
there. We only need an estimate on these last coefficients.

Let \(N\) be the integral closure of \(O\) in \(K\). It is finite
over \(O\) by separability and the trace pairing, hence free of
rank \([K:L(t)]<p\). We claim that \(D=D_l\) preserves \(N\)
and \(\sqrt{tN}\). First, any derivation \(E\) of \(N\) with
\(E(t)=0\) preserves every prime \(\mathfrak p\) above \(t\).
For \(x\in\mathfrak p\), a monic equation over \(O\) of degree
less than \(p\) is obtained from multiplication by \(x\) on \(N\).
In the residue field of \(O\) its reduction has zero as a root.
Factoring out the highest power of the indeterminate gives
\(x^m u\in tN\) for \(0<m<p\) and \(u\notin\mathfrak p\).
Apply \(E^m\) and reduce modulo \(\mathfrak p\).
All terms except \(m!u(Ex)^m\) contain \(x\), so \(Ex\in\mathfrak p\).

To remove possible poles of \(D\), put
\(I_D=\{a\in N\mid aD(N)\subseteq N\}\). It contains a nonzero
element of \(O\) by clearing denominators on a finite basis, since
\(D(O)\subseteq O\). If it is proper, take an associated prime
\(\mathfrak p=(I_D:v)\) with \(v\notin I_D\). This prime lies over
\(t\). For every \(a\in I_D\), the derivation \(aD\) preserves
\(\mathfrak p\) by the preceding argument. Its reduction
vanishes on \(L\), since \(a\in I_D\subseteq\mathfrak p\)
and \(D(O)\subseteq O\). It therefore vanishes on \(N/\mathfrak p\), a field
extension of \(L\) of degree less than \(p\), hence separable.
It follows for every \(x\in N\) that
\[
 (vDx)\mathfrak p\subseteq\mathfrak p,
\]
because \(zv\in I_D\) for \(z\in\mathfrak p\).
The determinant trick on the nonzero finitely generated ideal
\(\mathfrak p\) makes \(vDx\)
integral over \(N\), so \(vDx\in N\). This contradicts
\(v\notin I_D\). Thus \(D\) preserves \(N\), and the claim follows
by intersecting the primes above \(t\).

The image of \(b\) lies in \(\sqrt{tN}\) because a power of \(b\)
belongs to \(J_j+(h)\). Thus every \(c_l\) lies in this radical on
each factor. Choose a common \(m\ge1\) for which \(c_l^m/t\) is
integral on every factor. For a lift \(C\in T\) of \(c_l\), both
\(C\) and \(C^m/t\) are integral over \(O\), since a monic equation
modulo nilpotents becomes an equation after taking a power.
Consequently \(R'=R[C,C^m/t]\) is finite over \(R\) and
\(t^u R'\subseteq R\) for some \(u\). For \(q\ge m(u+1)\),
\[
C^q=t^{u+1}(C^m/t)^{u+1}C^{q-m(u+1)}\in tR .
\]
Lift the coefficients of \eqref{gradient} to \(T\). The error
in each entry is nilpotent. There are only finitely many rows
and coefficients, so we may choose \(r_0\) such that for every
\(r\ge r_0\), \(q=p^r\) satisfies all the bounds above and raising
to the \(q\)-th power kills every error. Raise the row identity
entrywise to this power and multiply by the original column \(U\).
The terms from \(h\) and \(G_j\) vanish by hypothesis and all
remaining terms belong to \(tR\). Intersect with \(B_j\) to conclude.
\end{proof}

\section{Successive division, including weight zero}\label{division}

\begin{proof}[Proof of Theorem~\ref{algebra}]
Take \(q\) as in Lemma~\ref{branchlemma} and put
\[
C_j=B_j/(f_{j+1}^q,\ldots,f_n^q),\qquad C_n=B_n=A .
\]
For each \(j=0,\ldots,n\) we construct by induction a column
\(V\in S^n\) with nonzero image in \(C_j^n\) and with \(V_i\) of
weight \(qw_i-\rho\) for some \(\rho\ge0\). The first two conditions
below come from the division argument of Ma \cite[Proposition~3.2]{ma}.
The third keeps track of the original derivation as long as \(\rho=0\).
\begin{align}
 [f_l,V]_q&=0\text{ in } C_j\quad(j<l\le n),\label{weak}\\
 [a,V]_q&=0\text{ in } B_j\quad(a\in G_j),\label{strong}\\
 \rho=0&\ \Longrightarrow\ V_i=Y_i^q\text{ in }S\quad\text{for all }i.\label{keep}
\end{align}

Start at \(j=0\) with \(\rho=qs\) and \(V_i=Y_i^q\). Equations \eqref{ordered}
imply \eqref{weak}, and \eqref{strong} is empty. To see that \(V\)
has nonzero image in \(C_0^n\), recall that \(k\) is finite, so
\(S^q=k[x_1^q,\ldots,x_n^q]\). The monomials with all exponents
less than \(q\) form a basis of \(S\) over \(S^q\).
If \(Y_i^q\in(f_1^q,\ldots,f_n^q)\), projection onto the summand
of \(1\) expresses \(Y_i^q\) as \(\sum_l a_l^q f_l^q\).
Taking \(q\)-th roots gives \(Y_i\in I\), which is impossible for
an \(i\) with \(\bar Y_i\ne0\).

Suppose now \(j<n\), and write \(h=f_{j+1}\), \(d=d_{j+1}\). Before dividing by
\(h\) we need the equality
\begin{equation}\label{key}
 [h,V]_q=0\quad\text{in } B_j .
\end{equation}
Equation \eqref{weak} gives this equality in \(C_j\).
For \(\rho>0\) it also holds in \(B_j\), since its degree
\(qd-\rho\) is less than the least degree \(qd\) of the relations
added in passing to \(C_j\). For \(\rho=0\), equation \eqref{keep}
identifies the left side with \((\delta f_{j+1})^q\), which is
zero in \(B_j\) by \eqref{ordered}. This is the
only step where we need the ordering among equations
of the same weight.

Choose \(\nu\) maximal with \(V=h^\nu W\) in \(C_j^n\). Since
\(h^q=0\) and the image of \(V\) is nonzero, \(0\le\nu<q\).
By taking homogeneous components we may choose \(W_i\in S\) of
weight \(qw_i-\rho'\) where \(\rho'=\rho+\nu d\). For \(\nu=0\)
take \(W=V\). The image of \(W\) in \(C_{j+1}^n\) is nonzero by
maximality. If \(\rho'=0\), then \(\rho=\nu=0\), so \eqref{keep}
persists. The annihilator of \(h^\nu\) in \(C_j\) is \(h^{q-\nu}C_j\),
because \(h\) is regular modulo \(f_{j+2}^q,\ldots,f_n^q\) in \(B_j\)
by freeness over \(P_j\). Hence for \(l>j+1\), \eqref{weak} makes
\([f_l,W]_q\) a multiple of \(h^{q-\nu}\), which vanishes modulo
\(h\). This proves \eqref{weak} at the next stage.

If \(a\in G_j\cup\{h\}\) and \(\partial_i a\ne0\), then \(w_i<d\)
by \eqref{strict} and \(h\in\m^2\). For these indices
\(V_i-h^\nu W_i\) has weight \(qw_i-\rho<qd\), so it already
vanishes in \(B_j\). Thus \([a,V]_q=h^\nu[a,W]_q\) in \(B_j\).
The left side vanishes by \eqref{strong} and \eqref{key}. Since
\(h\) is regular in \(B_j\), we have \([a,W]_q=0\) there. Lemma~\ref{branchlemma} now gives
\([b,W]_q\in hB_j\) for \(b\in G_{j+1}\), proving \eqref{strong}
in \(B_{j+1}\).

At the final stage \eqref{strong} says \(V_i=[x_i,V]_q=0\) in
\(B_n=C_n\) for every \(i\), contradicting nonvanishing.
\end{proof}

\section{Coefficients in a finite field}\label{finite}

\begin{theorem}\label{positive}
Let \(k\) be a finite field of characteristic \(p\). Suppose
\(A=H^*(X;k)\) is a weighted Artinian complete intersection
concentrated in even degrees, with \(\ell=\dim_k A<p\). For any
Serre fibration as in Section~\ref{coefficient} with this fibre
and any local system of \(k\)-vector spaces pulled back from the
base, the cohomology spectral sequence collapses at \(E_2\).
The associated graded and restriction formulas hold over \(k\).
\end{theorem}

\begin{proof}
It suffices to show that \(G=\Aut_{\rm gr}(A)(k)\) has order prime
to \(p\). Indeed, by Theorem~\ref{algebra} the map \(\partial\)
in Section~\ref{coefficient} is injective. Averaging a linear left
inverse over \(G\) supplies the required equivariant splitting, and
the argument with dual local systems then applies over \(k\).

Write \(h_i=\dim_k A^i\) and \(m=\sum_i(d_i-w_i)\) in the notation
of Section~\ref{triangular}. The Hilbert series
\(H(z)=\prod_i(1-z^{d_i})/(1-z^{w_i})\) satisfies
\(z^m H(z^{-1})=H(z)\). In particular \(h_m=h_0=1\) and
\(h_i=h_{m-i}\). These dimension statements suffice, even for an
ordinary weighted complete intersection with no parity hypothesis.

If \(p\) divides \(|G|\), take \(g\in G\) of order \(p\)
and set \(N=g-1\). Then \(N^p=0\). For an indeterminate \(T\) put
\[
P(T)=\sum_{j=0}^{p-1}\binom{T}{j}N^j,\qquad
D=P'(0)=\sum_{j=1}^{p-1}(-1)^{j-1}N^j/j .
\]
This \(D\) is nonzero and nilpotent since it is \(N\) times a unit.
For homogeneous \(x\in A^a\), \(y\in A^b\), the identity
\[
P(T)(xy)=(P(T)x)(P(T)y)
\]
holds at every element of the prime subfield by the binomial theorem.
For nonzero \(x,y\) the right-hand side has degree at most
\(h_a+h_b-2\), since \(N^{h_i}\) kills \(A^i\).
If \(a\ne b\) this is less than \(p\). For \(a=b\) with \(2a\ne m\)
the same follows from \(h_a=h_{m-a}\). The left-hand side always
has degree less than \(p\). In these cases equality holds as
polynomials. Differentiating at \(T=0\) gives the Leibniz rule for \(D\).

For \(a=b=m/2\), \(g\) acts trivially on the one-dimensional
\(A^m\) because \(g^p=1\). Hence for every \(i\in\mathbb F_p\)
we have \((g^i x)y=x(g^{-i}y)\). Both sides of
\[
           (P(T)x)y=x(P(-T)y)
\]
have degree less than \(p\) and agree on \(\mathbb F_p\).
Differentiating gives \(D(x)y+xD(y)=0=D(xy)\). This also works
in characteristic two. We have constructed a nonzero nilpotent
derivation of weight zero, contradicting Theorem~\ref{algebra}.
\end{proof}

\subsection{Averaging in characteristic zero}

We can also obtain the left inverse in Section~\ref{coefficient}
directly from the finite group calculation. In characteristic zero
the group can be infinite. It suffices to average the matrix entries
which occur in the formula for a left inverse. Let \(k\) have characteristic
zero and let \(\Gamma\) be any subgroup of the graded automorphism
group of a weighted complete intersection as above. Write
\(\mathcal R\) for the algebra of functions on \(\Gamma\) generated
by the matrix entries of \(g\) and \(g^{-1}\) in a homogeneous basis.
There is a left-translation-invariant \(k\)-linear functional
\(\lambda\colon\mathcal R\to k\) with \(\lambda(1)=1\).

Choose a finitely generated coefficient ring as in
Section~\ref{triangular}, using the presentation and a homogeneous
basis of \(A\). Include \(1/\ell!\) and the coefficients of the polynomial
identities expressing products of basis elements modulo the
relations. For each finite subset \(T\subset k\) adjoin its elements
to this ring to obtain \(R_T\), and choose a residue field \(k_T\)
at a maximal ideal. Thus \(\operatorname{char} k_T>\ell\).
The subgroup \(\Gamma_T\) of \(\Gamma\) whose
matrices and inverse matrices have entries in \(R_T\) reduces to
a group of graded automorphisms of the specialized algebra. Its
image \(G_T\) has order prime to the residue characteristic by the
preceding calculation.

Order the finite subsets by inclusion. Fix a polynomial expression for
\(f\in\mathcal R\). For all sufficiently large \(T\) its coefficients
lie in \(R_T\). Evaluating this polynomial on \(G_T\) gives the
same result as evaluating \(f\) on lifts in \(\Gamma_T\) and then
reducing. Thus any two expressions agree after reduction as soon
as both are defined. Let \(\lambda_T(f)\in k_T\) be the average of this
function over \(G_T\).

Consider the product of the fields \(k_T\) modulo the ideal of
families which are eventually zero. Reduction embeds \(k\) in this
quotient, since any given scalar belongs to \(R_T\) eventually
and so does its inverse if it is nonzero. The family
\((\lambda_T(f))_T\), filled in arbitrarily where undefined, gives
a \(k\)-linear map from \(\mathcal R\) to the quotient taking
\(1\) to \(1\). It is invariant under left translation by each
\(g\in\Gamma\), since \(g\in\Gamma_T\) eventually. Compose with a
\(k\)-linear retraction onto \(k\) to obtain \(\lambda\).

For an equivariant injection \(i\colon V\to W\) of finite-dimensional representations
whose matrix coefficients are in \(\mathcal R\), take a linear
retraction \(r\). Apply \(\lambda\) entrywise to
\(g\mapsto g_V r g_W^{-1}\). The resulting map still retracts \(i\)
and is equivariant by invariance of \(\lambda\). This applies to
\(\partial\) and, with the descent in Corollary~\ref{torus}, to
representations defined over \(\Q\).

\subsection{Sharpness of the bound}
In characteristic \(p\) the \(p\)-dimensional algebra
\(k[x]/(x^p)\) admits the derivation \(d/dx\), as observed by
Ma \cite[(1.4)]{ma}. We show that at equality the topological
conclusion can also fail. For each prime \(p\) we give two fibrations
with \(d_3\ne0\) for constant coefficients in any field \(k\) of
characteristic \(p\). Put \(n=p-1\). Both have fibre \(\mathbb{CP}^n\). In the first,
\[
  \mathbb{CP}^{n}\longrightarrow BU(n)\longrightarrow BPU(p),
\]
the universal first Chern class restricts to \(p\) times the hyperplane
class, with the common normalization over \(k\) given below. In the
second example the base is a simply connected finite complex of
dimension three.

Let \(G=PU(p)\) and let \(H\) stabilize \(L_0=\C e_1\). Its inverse image in
\(U(p)\) is the block subgroup \(K=U(1)\times U(n)\). The action of \((z,D)\in
K\) on \(\Hom(L_0,\C^p/L_0)\) is \(z^{-1}D\). This representation identifies
\(H\) with \(U(n)\), since it is onto and its kernel in \(K\) consists precisely
of the scalar matrices.

We use a variant of Milnor's join construction
\cite[\S\S2--3]{milnor} in which the heights need not sum to one.
Take the cone \(CG=([0,1]\times G)/(\{0\}\times G)\). Let \(E\subset
(CG)^{\mathbb N}\) consist of sequences whose set of coordinates of positive
height is finite and nonempty. Give \(E\) the subspace topology and the diagonal
left action. On the open set where coordinate \(i\) has positive height, its
label in \(G\) gives a principal bundle chart. To contract \(E\), first shift
every coordinate one place to the right. With indices starting at zero, change
coordinate \(i\) from its original value to the original value at \(i-1\),
passing through the cone point during
\[
 [1/(i+2),1/(i+1)].
\]
Use the cone point as the value at \(-1\). When coordinate \(i\) starts to change, coordinate \(i+1\)
already has the old value of coordinate \(i\). Thus at least one
coordinate has positive height throughout the homotopy. Continuity follows
coordinatewise. Now raise the identity label to height one in coordinate zero
while shrinking the remaining heights to zero.

Use the quotient projection \(BU(n)=H\backslash E\to G\backslash E=BPU(p)\). The
orbit map \(G\to G/H=\mathbb{CP}^n\) has local sections. For instance, near
\(L_0\) choose a unit vector \(v\) on the line with first coordinate real and
positive. Twice the orthogonal projection onto \(\C(e_1+v)\) minus the identity
sends \(e_1\) to \(v\). Thus \(E\to H\backslash E\) is also principal, and the
displayed fibration is locally trivial. Let \(e\in E\) have the identity
label at height one in coordinate zero and all other heights zero.
The fibre over \(Ge\) is \(H\backslash G\), identified by inversion
with \(G/H\). Since \(E\) is
contractible and \(G,H\) are path connected,
both \(G\backslash E\) and \(H\backslash E\) are simply connected.

\subsection{Restriction to the fibre}
The representation of \(H\) on \(\Hom(L_0,\C^p/L_0)\) is the
isotropy representation. The resulting bundle over the fibre is the
tangent bundle of \(\mathbb{CP}^n\). For the classical calculation of
its integral Chern classes see Borel and Hirzebruch
\cite[Proposition~7.5 and \S15.1]{bh}. We give the degree-two
calculation directly over \(k\), to keep track of the generator when
the characteristic divides \(n+1\).

Write \(h\) for the Hopf projection \(S^{2n+1}\to\mathbb{CP}^n\). The circle
acts by scalar multiplication, so the orientation system is trivial. The Gysin
sequence gives
\(H^*(\mathbb{CP}^n;k)=k[x]/(x^{n+1})\), where \(x\) is the Euler
class for a choice of generator of \(H^1(S^1;k)\) on the fibre.
Indeed \(H^1(\mathbb{CP}^n;k)=0\) and multiplication by
\(x\) gives isomorphisms from degree \(i-2\) to degree \(i\) for \(2\le i\le
2n\). The cover by \(n+1\) contractible affine charts gives \(x^{n+1}=0\) by the
relative cup product. In the Gysin sequence the map \(H^{2n+1}(S^{2n+1};k)\to
H^{2n}(\mathbb{CP}^n;k)\) is therefore onto, hence an isomorphism. Exactness then
gives vanishing in all higher base degrees. Represent \(x\) by a normalized
cocycle \(a\) and choose \(b\) with \(db=h^*a\). The restriction of \(b\) along
\(z\mapsto ze_1\) represents a generator \(t\in H^1(U(1);k)\) by transgression.
We use this \(t\) to normalize all first Chern classes over \(k\).
Rescaling \(x\) rescales \(t\) and these classes by the same factor.

Write \(q\colon E\to H\backslash E\) for
the principal projection. Since \(E\) is contractible, transgression
gives an isomorphism
\(H^1(H;k)\cong H^2(H\backslash E;k)\). Define the universal first Chern class
\(c=[\alpha]\) by the determinant, using the cochain convention
\[
d\beta=q^*\alpha,\qquad
  [\beta|_{H e}]=\det^*t
  \quad\text{under }s\longmapsto s e.
\]
Here \(\alpha\) is normalized. The class \(\det^*t\) generates in degree one.
Indeed the first-column fibration of \(U(m)\) over \(S^{2m-1}\) makes
restriction to \(U(m-1)\) injective in degree one for \(m\ge2\). Induction
bounds the dimension by one, and a coordinate circle splits the determinant.
Thus \(c\) spans degree two.

Consider the right \(K\)-bundle \(r\colon U(p)\to\mathbb{CP}^n\), \(r(w)=wL_0\).
For a character \(\chi\colon K\to U(1)\), define the first
Chern class of the associated line by the same convention. A normalized
representative pulls back to a coboundary whose primitive can be chosen
to restrict to \(-\chi^*t\) on \(K\). The sign accounts for inversion between
right and left actions. The five-term sequence identifies the class on the base
by this restriction modulo classes from the total space. More explicitly, write
\(u,v\) for the pullbacks of \(t\) by \(z\) and \(\det D\). They form a basis of
\(H^1(K;k)\). The image from \(U(p)\) is spanned by \(u+v\), and pulling \(b\)
back by the first column gives a primitive for \(r^*a\) restricting to \(u\). If
\(\chi^*t=A u+B v\), then \(-\chi^*t=(B-A)u-B(u+v)\), giving the unique class
\((B-A)x\). Taking \(\chi(z,D)=z^{-1}\) gives \(x=c_1(L^\vee)\) for the
tautological line \(L\).

The fibre inclusion sends \(gH\) to \(H g^{-1}e\). Its composite with \(r\)
lifts to \(E\) by \(w\mapsto [w]^{-1}e\), where \([w]\) is the projective class
of \(w\). On \(K\) the group element acting on \(e\) corresponds to
\((z^{-1}D)^{-1}\). Thus the pulled-back primitive restricts to \(-\chi^*t\) for
\(\chi(z,D)=z^{-n}\det D\). This is the determinant character of
\(\Hom(L,\C^p/L)\), and we obtain
\[
c|_{\mathbb{CP}^n}=c_1\bigl(L^\vee\otimes(\C^p/L)\bigr)=(n+1)x.
\]
Over any field of characteristic \(p\) the restriction vanishes. Simple
connectivity puts \(x\) in \(E_2^{0,2}\), but it is absent from the edge image.
It has no incoming differential, and \(d_2\) lands in a zero row. Since every
later target beyond the third page lies below the axis, \(d_3x\ne0\).

\subsection{A finite base}
We give a direct construction over a suspension. It suffices to find
a map into \(PU(p)\) such that the orbit of a fixed line pulls the
hyperplane class back to a nonzero class.
Form the Moore space \(M=S^1\cup_{z\mapsto z^p}D^2\). The coordinate circle
\(d(z)=\operatorname{diag}(z,1,\ldots,1)\) gives a loop \(z\mapsto d(z^p)\)
homotopic to \(z\mapsto zI\) in \(U(p)\). Indeed the coordinate circles
are conjugate in the path-connected group \(U(p)\) and their pointwise
product is the central circle. Projecting this
homotopy to \(G\) extends \([d]\) to a map \(f\colon M\to G\) taking the cone
tip to the identity. Put \(o(m)=f(m)L_0\).

We claim \(o^*x\ne0\) over a field of characteristic \(p\). In the pullback
\(P=M\times_G U(p)\), the defining homotopy joins the central circle above the
tip to the lift by \(d\) of the original circle traversed \(p\) times. For any
class in \(H^1(P;k)\), its restriction to the central
circle is therefore \(p\) times its restriction along the lift by
\(d\), hence zero. Let \(F\colon P\to S^{2n+1}\) take the first column and let
\(\pi\colon P\to M\) be the projection. Since \(hF=o\pi\), an equality
\(o^*a=dw\) would give a cocycle \(F^*b-\pi^*w\) restricting to \(t\), a
contradiction. Indeed \(w\) vanishes on constant edges since \(dw\) vanishes on
constant triangles.

Glue two trivial projective bundles over the cones of the unreduced
suspension \(\Sigma M\). On the equator identify \((m,L)\) in the northern
chart with \((m,f(m)L)\) in the southern chart.
The composite of \(o\) with the inclusion of the south
pole fibre is nullhomotopic. Move to the equator, where the orbit becomes the
constant line \(L_0\) in the northern chart, and contract to the north pole. As
\(o^*x\ne0\), the edge image again misses \(x\). Since \(M\) is path-connected
with one cell in each dimension from zero to two, its suspension is simply
connected with two vertices and one cell in each dimension from one to three. We
obtain \(d_3x\ne0\) with fibre cohomology of dimension exactly \(p\).

\section{An infinite-monodromy example}\label{example}

We construct a fibration over the circle whose fibre has the
homotopy type of a four-cell complex \(X\). We want the action on
\(H^2(X;\Q)\) to have infinite order and to preserve the cup product.
The form \(a^2-2b^2\) suggests the example. Multiplying \(a+b\sqrt2\)
by \(3+2\sqrt2\) preserves the form. To realize the resulting integral
matrix it remains to choose the attaching map of the four-cell and
check that the matrix preserves its homotopy class.

Put \(C=\mathbb R/\mathbb Z\), \(S=\Sigma C\cong S^2\), \(J=C*C\cong S^3\)
and \(W=S\vee S\). The Hopf map is
\(\eta[u,s,t]=[u,s+t]\). Indeed, writing \(e(s)=\exp(2\pi i s)\), the pair
\(((1-u)e(s),u e(-t))\) parametrizes the unit sphere for the sum norm on
\(\C^2\), and its complex line depends only on \([u,s+t]\).
Let \(\eta_i\) be the composite with the \(i\)-th inclusion into \(W\). We take
\[
X=W\cup_\beta e^4,\qquad [\beta]=\eta_1-2\eta_2\in\pi_3(W),\qquad
M=\begin{pmatrix}3&4\\2&3\end{pmatrix}.
\]

\subsection{The attaching map}
We use the case of Hilton's composition formula for the Hopf map
and a wedge of two 2-spheres \cite[Theorem~A and (6.1)]{hilton}.
We include the calculation to specify the sign of the mixed term.
Base \(W\) at the common suspension pole. For a based map \(S\to W\)
close each meridian along the reversed meridian over zero to obtain a loop
family \(a(s)\) with \(a(0)\) nullhomotopic. In the group of free homotopy
classes \([C\times C,\Omega W]\) under concatenation, put
\[
L_a=a(s),\qquad R_a=a(t),\qquad
D(a)=L_a^{-1}a(s+t)R_a^{-1}.
\]
Classes trivial on both coordinate circles identify with \(\pi_3(W)\).
Indeed, a family trivial on \(s=0\) can be made constant there by
sliding both ends of each \(s\)-loop along a chosen nullhomotopy of
its marked point. This identifies the kernel with classes of families
\(C\to\Omega^2 W\). For injectivity, a free nullhomotopy becomes a
based one by adjoining the track of the marked point and its reverse.
Repeating for \(t=0\) gives the assertion. Evaluating at join time
\(u\) realizes this identification on \(J\). Indeed, collapsing the
contractible subcomplex \((C*\{0\})\cup(\{0\}*C)\) gives a homotopy
equivalence onto the cubical sphere. The two correction paths in
\(D(a)\) can be slid off at the
respective ends of the join, since only \(s\) survives at \(u=0\) and
only \(t\) at \(u=1\). The return path along the meridian over zero
is common to all the loops. Moving the upper pole along this path
removes it. Thus \(D(a)\) represents composition with \(\eta\).
These homotopies determine based classes since \(W\) is simply connected.

Each single-axis kernel is abelian by interchange of the two loop
products, and reversal of the corresponding parameter acts by inversion.
Thus \(D(a)\) and the commutator
\(K(a,b)=L_b^{-1}R_a L_b R_a^{-1}\), trivial on both axes, commute with
all coordinate families. Multiplication gives
\[
D(ab)=D(a)D(b)K(a,b).
\]
Centrality makes \(K\) biadditive. Simultaneous reversal fixes \(D(a)\)
and replaces \(a\) by its inverse, so \(D(a^{-1})=D(a)\).
Substituting \(b=a^{-1}\) in the formula for \(D(ab)\) now gives
\(1=D(a)^2 K(a,a)^{-1}\), so \(K(a,a)=D(a)^2\). Hence
\(D(a^{j+1})=D(a^j)D(a)^{2j+1}\) and \(D(a^m)=D(a)^{m^2}\)
for all integers \(m\). Taking the two inclusions for \(a,b\) gives
\[
D(a^m b^n)=D(a)^{m^2}D(b)^{n^2}K(a,b)^{mn}.
\]
This is the Hilton formula \((m^2,n^2,mn)\), with the sign of the
Whitehead product fixed by the displayed commutator.

Choose \(\beta\) by evaluating a representative of \(D(a)D(b)^{-2}\) on
\(J\). Choose a self-map of \(W\) inducing \(M^{\mathsf T}\) on
\(H_2(W;\mathbb Z)\), with columns \((3,4)^{\mathsf T}\) and
\((2,3)^{\mathsf T}\). This is a homotopy equivalence since
\(\pi_2(W)\cong H_2(W;\mathbb Z)\) and the inverse matrix is integral.
It preserves the attaching class since
\[
 (9,16,12)-2(4,9,6)=(1,-2,0).
\]
Use the attaching homotopy on a collar and rescale the remaining cone
linearly onto the whole cone. The extension \(f\) has degree one on
\(X/W\cong S^4\) and is a homotopy equivalence by homotopy invariance
of the mapping cone. In particular it induces integral homology isomorphisms.

\subsection{Cohomology and rational homotopy}
The simply connected CW complex \(X\) has four cells in dimensions
\(0,2,2,4\). Fix a generator \(z\) of \(H^2(S;\Q)\) and let
\(x,y\in V=H^2(X;\Q)\) restrict to \((z,0)\) and \((0,z)\) on \(W\).
Projection onto the first summand takes \(\beta\) to \(\eta\) up to
homotopy. The induced map \(X\to S\cup_\eta e^4\cong\mathbb{CP}^2\)
is an isomorphism on \(H^4\) by naturality of the connecting map from
\(H^3(J)\). It pulls a suitable multiple of the hyperplane class back
to \(x\), so \(t=x^2\ne0\).
Write \(xy=h t,\ y^2=k t\). We have \(f^*x=3x+2y,\ f^*y=4x+3y\)
and \(f^*t=t\). Applying \(f^*\) to \(x^2\) and \(xy\), respectively,
gives
\[
  1=9+12h+4k,\qquad h=12+17h+6k.
\]
Thus \(3h+k=-2,\ 8h+3k=-6\), so \(h=0\) and \(k=-2\).
Consequently the cup
matrix \(Q\) relative to \(t\) and the cohomology algebra satisfy
\[
Q=\operatorname{diag}(1,-2),\quad M^{\mathsf T}QM=Q,\quad
A=\Q[x,y]/(xy,2x^2+y^2).
\]
Indeed the two quadrics have no common factor, so they form a
regular sequence. Their quotient has basis \(1,x,y,x^2\), which
maps to a basis of \(H^*(X;\Q)\). In the algebra of compatible rational forms on singular simplices
(Appendix~\ref{rationalapp}) choose closed representatives of \(x,y\)
and primitives for the two relations. This defines a map from the
minimal Sullivan algebra
\[
 \Q[x,y]\otimes\Lambda(p,q),\quad |p|=|q|=3,\quad
dp=xy,\quad dq=2x^2+y^2.
\]
Koszul exactness gives the displayed four-dimensional cohomology, so the
map is a quasi-isomorphism. The rational homotopy ranks are two in
degrees two and three and zero otherwise by Appendix~\ref{rationalapp},
and \(\chi(X)=4\).
The substitution on \(x,y\) lifts to the automorphism
\(p\mapsto17p+6q,\ q\mapsto48p+17q\), as applying \(d\) verifies. Its inverse
has opposite off-diagonal entries. The lift and \(f^*\) agree on the cohomology
generators \(x,y\), hence on all of \(A\).

\subsection{The fibration over the circle}
The map \(f\) is a homotopy equivalence. To obtain a bundle over
the circle we replace it by a homeomorphism as follows. Let \(Y\)
consist of the sequences
\[
b=(z_i,\gamma_i)_{i\in\mathbb Z},\qquad z_i\in X,\quad
 \gamma_i(0)=f z_i,\quad\gamma_i(1)=z_{i+1},
\]
where the \(\gamma_i\) are paths in \(X\). Give \(Y\) the subspace
topology from \((X\times X^{[0,1]})^{\mathbb Z}\), with the compact-open
topology on the path space.
The shift \((\sigma b)_i=(z_{i+1},\gamma_{i+1})\) is a homeomorphism.
Evaluation \(P(b)=z_0\) has a section \(S_0\). Starting at \(z_0\),
iterate \(f\) forwards, taking constant paths. For the negative
indices iterate a homotopy inverse \(g\) backwards and use
\(fg\simeq 1_X\) for the paths. There is a homotopy \(K_r\)
from the identity to \(S_0P\) with \(PK_r=P\). To construct it, fix
\(z_0\) and proceed outwards in both directions. On the mapping path
space \(\{(z,\gamma)\mid\gamma(0)=fz\}\) the projections to \(z\)
and to \(\gamma(1)\) are Hurewicz fibrations and homotopy equivalences.
Each therefore has the right lifting property with respect to the cofibration
\(\partial I\times Y\hookrightarrow I\times Y\), where \(I=[0,1]\).
This gives the next pair with both ends of the homotopy prescribed.
Continuity follows coordinatewise.

Write \(H_r(b)\) for the zeroth path at time \(r\) and
\(B_r=\sigma^{-1}K_r\sigma\). Thus \(H_0=fP\), \(H_1=P\sigma\) and
\(H_rS_0=f\).
Write \(T_f\) and \(T_\sigma\) for the mapping tori, with
\([1,z]=[0,fz]\) in \(T_f\) and similarly for \(T_\sigma\).
Define maps \(T_f\to T_\sigma\) and \(T_\sigma\to T_f\), respectively, by
\[
 [r,z]\longmapsto[r,B_r S_0 z],\qquad [r,b]\longmapsto[r,H_r(b)].
\]
For the first map the end condition follows from
\(\sigma B_1 S_0=K_1\sigma S_0=S_0 f\), and for the second from
\(H_1=P\sigma\) and \(H_0=fP\). Both maps preserve the circle
coordinate. The first restricts to \(S_0\) over zero. The composite on \(X\)-coordinates
deforms from \(H_r B_r S_0\) to \(f\) by increasing the first parameter
to one and decreasing the second to zero. For the composite on \(T_\sigma\), deform
\(H_r(b)\) first to \(H_r(K_{1-r}b)\), then to \(H_1(K_{1-r}b)\),
by linear interpolation of parameters. The resulting composite
\(B_r K_1\sigma K_{1-r}\) deforms to \(\sigma\) by scaling all three
subscripts to zero together. These deformations respect the end
identifications. Advancing once around each torus is homotopic to the
identity, proving a homotopy equivalence of total spaces. This last
homotopy moves over the circle.

The projection \(T_\sigma\to C\) is a bundle with fibre \(Y\simeq X\).
Transport on cohomology is pullback by the inverse of transport
on points. Since
\(fP\simeq P\sigma\), the loop of
winding \(-1\) acts by \(f^*\) under \(P^*\). Its eigenvalues on
\(V\) are \(3\pm2\sqrt2\). Pullback to \(C\times Z\) for
path-connected \(Z\) retains this infinite image on the circle factor.
By Theorem~\ref{top} the spectral sequence of each pullback collapses
for every rational local system on \(C\times Z\). Taking \(Z\) to be a torus
gives connected CW bases of arbitrarily high dimension.

\subsection{The left inverse in this example}
In degree shift \(-2\) the map \(\partial\) of Section~\ref{coefficient}
has an explicit left inverse commuting with monodromy. For
\(T\in\End^{-2}(A)\) write \(T(w)=Q(u,w)\) for \(w\in V\)
and \(T(t)=v\in V\). For any
\(D\in\Hom^{-2}(A\otimes A,A)\) define \(s\in V\) by
\(D(w,t)=Q(s,w)t\) and contract \(D|_{V\otimes V}\) by \(Q^{-1}\) to
obtain \(c\in V\). For \(D=\partial T\) we have
\(s=-u-v,\ c=2v-2u\), so
\[
v=\tfrac14c-\tfrac12s,\qquad u=-\tfrac14c-\tfrac12s.
\]
Since \(f^*\) preserves \(Q\) and fixes \(t\), these formulas give
the required equivariant left inverse. The accompanying exact calculation
checks the isometry, the attaching identity and this left inverse on a basis.

\appendix

\section{The positive Euler criterion}\label{rationalapp}

Fix a simply connected pointed space \((X,x)\) and use rational cohomology.
We prove the following form of Halperin's theorem \cite{halperin,fht},
used in Theorem~\ref{top}.
The algebra \(H^*(X)\) is a weighted Artinian complete intersection
concentrated in even degrees if and only if
\[
 \dim H^*(X)<\infty,\qquad
 \dim\Bigl(\bigoplus_{j\ge2}\pi_j(X,x)\otimes_{\mathbb Z}\Q\Bigr)<\infty,
 \qquad \chi(X)>0.
\]
Here \(\chi(X)=\sum_j(-1)^j\dim H^j(X)\).

We first relate the generators of a minimal
model to the rational homotopy groups. For this we pass to the
space of based loops, one degree at a time. We then show that if
there are only finitely many generators, positivity of the Euler
characteristic forces the polynomial parts of the differentials
of the odd generators to be a regular sequence.

\subsection{Forms and minimal models}
For a simplicial set \(K\) let \(A(K)\) be the commutative differential
graded algebra of forms on all its simplices, including degenerate ones,
compatible with face inclusions. To a single \(0\)-simplex we assign
\(\Q\). For a simplex of positive dimension, let \(B\) be the algebra
of compatible forms already defined on its proper faces. To the
simplex we assign the polynomial cone
\[
 \Q\oplus tB[t]\oplus dt\,B[t],\qquad d(t)=dt .
\]
Evaluation at one gives the boundary restriction, surjective in each
degree. Integration of the \(dt\) term from zero to \(t\) contracts
the cone to the scalars. Thus the usual acyclic models argument
compares this diagram with ordinary cochains on ordered simplices.
Indeed one extends a unital linear map from the boundary and corrects its failure
to commute with \(d\) using the contraction of the source modulo
constants. The same induction gives homotopy uniqueness, also with
the tensor square as source. Comparing multiplication with the
Alexander--Whitney product gives a natural ring isomorphism
\(H^*A(K)\cong H^*(K)\). Write \(A(Y)=A(\operatorname{Sing}Y)\)
for a space \(Y\). Since we impose only face compatibility,
forms on the simplicial point also involve its degenerate simplices.
Their cohomology is \(\Q\).

When \(H^0A=\Q\) and \(H^1A=0\), construct a quasi-isomorphism
\(M=(\Lambda V,d)\to A\), where \(\Lambda\) denotes the free
graded-commutative algebra, \(V=V^{\ge2}\), and \(dV\) is decomposable.
In degree \(j\), adjoin closed generators for the missing classes in
degree \(j\) and generators whose differentials represent a basis
of the kernel in degree \(j+1\), mapping the latter to primitives.
The absence of degree-one generators ensures that the new map is
bijective on cohomology through \(j\) and injective in degree \(j+1\).
Each degree stabilizes. Induction shows that \(V^j\) is finite-dimensional
if cohomology is finite-dimensional in each degree.

\subsection{Passage to loops}
For a pointed path-connected space \((Y,b)\), let \(S\) consist of
singular simplices labelled by a path class from \(b\) to the initial
vertex. Restriction transports the label along the corresponding
edge. From the vertex labelled by the constant path at \(b\)
choose edges to all vertices. Each edge together with the chosen
edges to its endpoints bounds a triangle by the defining path homotopy.
The singular set \(T\) of paths starting at \(b\) maps to \(S\)
by endpoints with their path classes. Its fibre over the distinguished
vertex is the singular set of \(Z=\Omega_0Y\), the path component
of the constant loop.

Suppose \(A(S)\) has a minimal model \(M\) as above, finite in each
degree. We claim that \(A(Z)\) admits a quasi-isomorphism from
\((\Lambda(sV),0)\), where \(|sv|=|v|-1\).
For a homogeneous basis of \(V\) use the free algebra \(P\) on pairs \(y_v,x_v\) with
\(dy_v=x_v\), \(|x_v|=|v|\). The substitution
\(y_v\mapsto t y_v,\ x_v\mapsto t x_v+dt\,y_v\) gives a contraction
\(h\) by integration. Embed \(M\) recursively by
\[
 \iota(v)=x_v+h(\iota(dv)).
\]
The correction uses earlier pairs and belongs to the ideal \((x_v)_v\),
since \(h\) takes its square into that ideal. Triangular substitution
therefore gives \(P=M\otimes\Lambda(sV)\) as graded algebras and
\(\Q\otimes_M P=(\Lambda(sV),0)\).

We choose the map \(M\to A(S)\) in the construction of the minimal
model so that forms of positive degree restrict to zero on the
distinguished simplicial point. This is possible since restriction
to the point is split and the quotient of its forms by the scalars
is acyclic. Extend \(M\to A(S)\to A(T)\) to a map \(w\colon P\to A(T)\)
by taking successive primitives, using contractibility of the path
space. On the fibre this map factors through \(\Q\otimes_M P\).

We show that the induced map on the fibre is a quasi-isomorphism.
For each simplex \(\sigma\) consider the map
\[
A(\Delta[p])\otimes_M P \longrightarrow
A(T\times_S\Delta[p]),\qquad \sigma\in S_p .
\]
It sends \(\alpha\otimes u\) to
\(\operatorname{pr}_2^*\alpha\cdot\operatorname{pr}_1^*w(u)\).
Here \(\Delta[p]\) is the standard simplicial \(p\)-simplex.
Although forms need only agree on faces, a section of either
system must commute with pullback along every order map.
In both systems compatible boundary data extend by lifting
forms from the union of faces. Restrictions to vertices are
quasi-isomorphisms. On the left filter by fibre degree, which the
terms beyond the base differential strictly lower. On the right
apply the prism argument of Section~\ref{coefficient} to the
unlabelled pullback of the path fibration, then restrict to the
summand specified by the label. Indeed a label is
recovered from its restriction to any vertex, so projection onto
this summand commutes with restriction. On global sections the map
is \(A(S)\otimes_M P\to A(T)\), since the fibre algebra is finite
in each degree. Filtering by fibre degree as above shows that
\(P=M\otimes_M P\to A(S)\otimes_M P\) is a quasi-isomorphism.
Since \(P\) and \(A(T)\) both have the cohomology of a point,
the comparison on global sections is a quasi-isomorphism.

To pass from this global statement to the fibre, take the mapping
cones of the local comparisons, shifted if necessary to start in
degree zero. Restrictions induce isomorphisms on their cohomology
and their global sections form an exact complex. Suppose some local
cone has nonzero cohomology.
In the lowest such degree transport a nonzero vertex class along
the chosen edges. The triangles ensure consistency.
Choose cocycles in order of increasing dimension. On a degenerate
simplex take the pullback from its unique nondegenerate source.
This agrees with the prescribed values on faces, since the composite
of a face inclusion with the degeneracy factors as a surjection
followed by an injection. On a nondegenerate simplex choose a
representative of the prescribed class. Its discrepancies with
the boundary values are exact on each face, by restriction to a
vertex. To see that the primitives glue, consider an exact cocycle on
each face, compatible under restriction, of degree no greater than
the chosen minimum. Extend primitives one face at a time in order
of increasing dimension. A primitive on the next face differs from
the prescribed primitives on its boundary by compatible closed
elements of one lower degree. These are individually exact by
minimality, hence have a compatible primitive by induction on degree.
At the bottom degree an exact element is zero. Extend the resulting
correction from the boundary and subtract its differential. This
constructs compatible primitives on the whole boundary of the
original simplex. Extend the resulting primitive to the simplex
and subtract its differential from the chosen cocycle. The cocycles
now agree on faces. This gives a global class nonzero at a vertex,
contradicting global exactness.

At the distinguished vertex the action of \(M\) factors through
the augmentation. The source of the comparison there is therefore
\(A(\Delta[0])\otimes\Lambda(sV)\). Since \(H^*A(\Delta[0])=\Q\),
the inclusion of \(\Lambda(sV)\) is a quasi-isomorphism. Its composite
with the comparison is the required map to \(A(Z)\).

\subsection{Removing the generators of degree one}
Passing to loops can introduce generators of degree one.
To repeat the argument we remove these generators by passing to the
labelled simplicial set.
Let \(Y\) now be the path component of a constant loop \(b\),
based at \(b\). If \(\dim H^1(Y)<\infty\), forgetting labels induces
\[
H^*(Y)/(H^1(Y))\ \cong\ H^*(S),
\]
where the denominator is the ideal generated in degree one.
Write \(G=\pi_1(Y,b)\) and \(C_U=C^*(S)^U\) for \(U\le G\).
The action is by translation of the labels, so \(C_G=C^*(Y)\).
The group \(G\) is abelian and each translation
\(T_a\) acts trivially on \(H^*(C_U)\). Indeed multiplication by a
loop, with the unit homotopies at the ends, gives a self-homotopy of
the identity tracing \(a\) at \(b\). Its labelled prism commutes
with translations.

Induct on \(\dim\Hom(G/U,\Q)\) to show that \(H^*(C_G)\to H^*(C_U)\)
is surjective with kernel contained in the indicated ideal.
If this dimension is zero, \(G/U\) is torsion. There is an invariant
linear functional on all \(\Q\)-valued functions on \(G/U\) taking
\(1\) to \(1\). Indeed no nonzero constant is a finite sum of
translation differences, by averaging over the finite subgroup
generated by those translations. Extend linearly modulo differences.
Applying this functional to translates of cochains gives a retraction
to \(C_G\), inducing the identity after inclusion by averaging the
prism primitives.

Otherwise choose a character \(\phi:G/U\to\Q\) and \(a\in G\) with \(\phi(a)=1\).
For \(U'=U+\mathbb Z a\) the character dimension drops by one. We have
\[
 0\longrightarrow C_{U'}\longrightarrow C_U
 \xrightarrow{T_a-1} C_U\longrightarrow0 ,
\]
exact since differences can be solved on every infinite cyclic orbit.
As \(T_a-1\) vanishes on cohomology, \(H^*(C_{U'})\to H^*(C_U)\)
is surjective. Thus every class comes from \(Y\) by induction.
To compute the connecting map, use reference paths to identify
vertex labels with \(G\). Applying \(\phi\) to the labels gives a
function \(u\) satisfying \(T_a u-u=1\). Its coboundary \(du\) is
the pullback of a cocycle representing the character on \(Y\). For
a cocycle \(z\) from \(Y\), \((T_a-1)(u\smile z)=z\). The connecting
class in \(H^*(C_{U'})\) is therefore represented by
\(d(u\smile z)=du\smile z\).
Thus a class from \(Y\) vanishing in
\(H^*(C_U)\) differs by a product with \(\phi\) from a class vanishing
in \(H^*(C_{U'})\). This proves the kernel bound by induction.
For \(U=0\) every character becomes exact by the same formula.

\subsection{The rational homotopy groups}
Assume that \(H^i(X)\) is finite-dimensional for every \(i\).
The minimal model of \(X\) has only finitely many generators in
each degree. Lowering degrees by one and removing generators of
degree one preserve this property. Since the generators have
positive degrees, each model is finite-dimensional in each degree.
In the loop model the ideal
generated by \(H^1\) is just the ideal of the degree-one generators.
Hence the free algebra on the remaining generators, with zero
differential, is a model for the labelled loop complex. Choose
closed representatives for these generators vanishing at the
distinguished simplicial point as above. This gives the model
required for the next step.

Start at \(X\), where the labels are unique. Each passage to loops
lowers generator degrees by one. A generator of degree \(j\) thus
contributes to degree one after \(j-1\) passages. We keep the
degree-one generators at this last step.
For \(j\ge2\) this gives vector space isomorphisms
\[
V^j\cong H^1(\Omega^{j-1}_0X)
 \cong \Hom(\pi_j(X,x),\Q).
\]
Here \(\Omega_0^i\) denotes \(i\) iterations of taking the path component
of the constant loop. The last isomorphism evaluates periods on loops, using
\(\pi_1(\Omega^{j-1}_0X)=\pi_j(X,x)\). By the universal property of rationalization the character space
is the linear dual of \(\pi_j(X,x)\otimes_{\mathbb Z}\Q\). As
\(V^j\) is finite-dimensional, the latter vector space is finite-dimensional
of the same rank. Compare Sullivan's minimal model theorem
\cite[Theorem~10.1]{sullivan}, stated there for nilpotent spaces of
finite type over the integers. Here we only need the vector space
isomorphisms degree by degree. For finite total cohomology,
rational ellipticity
is therefore equivalent to \(\dim V<\infty\).

\subsection{The polynomial parts of the differentials}
Assume both finiteness conditions. Write
\(M=R\otimes\Lambda(u_1,\ldots,u_s)\) with
\(R=\Q[x_1,\ldots,x_r]\) on the even generators and the \(u_j\) odd.
Let \(f_j\) be the polynomial part of \(du_j\) and \(I=(f_j)_j\).
We first prove that \(R/I\) is finite-dimensional by deleting generators in increasing
degree. The next generator \(v\) is closed in the current algebra
\(D\). Boundedness of cohomology passes to \(B=D/(v)\) by the
multiplication sequence for even \(v\). For odd \(v\) of degree \(t\ge3\),
the ideal \((v)\) is a shifted copy of \(B\). Hence
\(H^{n+t-1}(B)\to H^n(B)\) is surjective for large \(n\).
This connecting map preserves the decreasing word-length filtration
since differentiation increases length and division by \(v\)
removes one factor. If \(d\) bounds the generator degrees, a monomial
of degree \(m\) has length at least \(m/d\). For fixed sufficiently
large \(n\), iterate the surjections from degrees \(m=n+j(t-1)\).
Once \(m/d>n/2\) the image is zero, since all generators have degree
at least two. Thus \(H^n(B)=0\).
Thus at each even deletion a power of the generator is exact.
Polynomial projection puts that power in \(I\) modulo earlier even
variables, proving their nilpotence modulo \(I\) inductively.

Filter \(M\) by taking in \(F^aM\) the span of the monomials of
internal weight at least \(a\), where the internal weight is the
total degree plus the number of odd factors.
The weight-preserving differential is the Koszul differential
\(u_j\mapsto f_j\). Every other term increases exterior degree.
Koszul homology is finite since it is finitely
generated over \(R\) and multiplication by each \(f_j\) is
null-homotopic. The filtration is finite in each degree. Internal
weights are even, so exterior and total degrees have the same parity.
Write \(H_i(K)_a\) for the Koszul homology in exterior degree \(i\)
and internal weight \(a\). Its alternating Hilbert series
\(P(z)=\sum_{i,a}(-1)^i\dim H_i(K)_a\,z^a\) is a polynomial satisfying
\[
P(1)=\chi(X),\qquad
P(z)\prod_i(1-z^{|x_i|})=\prod_j(1-z^{|u_j|+1}).
\]
The first identity follows from invariance of the Euler characteristic
from the finite first page onward. The second follows by taking
alternating sums of dimensions in each weight. Positivity of \(\chi(X)\) forces \(r=s\) by the
orders of vanishing at one.
Choose \(x_i^{N_i}\in I\) for each \(i\). These powers form a regular sequence.
Reducing the Koszul complex successively by these powers raises
the highest nonzero homology index by one at each step, by the
multiplication sequence and null-homotopy. If the highest index
was \(q\) to begin with, we obtain \(q+r\le s=r\), since the
Koszul complex has length \(s\). Thus all positive Koszul homology
vanishes.

It follows that the \(f_j\) form a regular sequence. Indeed, delete
the last equation. The multiplication sequence shows that
multiplication by \(f_s\) is surjective on each positive Koszul
homology group of the shorter sequence. Since \(f_s\) has positive
weight and the grading is bounded below, these groups vanish.
The same sequence gives injectivity on zeroth homology. Continuing
in this way proves regularity.
Projection \(M\to R/I\) now induces an isomorphism on the first
page and hence on cohomology as algebras.

Conversely, eliminate relations having linear terms in an even complete-intersection
presentation. The remaining variables are even by indecomposability.
Represent them by closed forms and send one odd generator per equation
to a primitive of that equation. We can again take the forms and
primitives to vanish at the distinguished simplicial point. Regularity makes this finitely generated
minimal algebra a model by the Koszul calculation. Apply the loop
argument to this model. The only possible nonzero rational homotopy
groups occur in the degrees of its generators, with ranks given by
their multiplicities. Thus the rational homotopy has finite total
dimension. Since cohomology is even and contains the unit, its
Euler characteristic is the positive dimension of the quotient.
This proves the converse.

\clearpage
\section*{The formalization}

For a positively elliptic fibre the Lean proof of Theorem~\ref{top}
deduces the complete intersection presentation from the hypotheses
in Appendix~\ref{rationalapp}. It constructs the spectral sequence
from singular cochains and proves the formulas for the second page,
the associated graded groups and the image of restriction to the fibre.

\subsection*{Use of AI tools}
The research, the programs and a draft of this paper were developed
with the assistance of AI models. The main AI contributions to the proof came from
GPT-6.3 Astra. The author is responsible for the content.

\subsection*{Availability of the proof}
The accompanying sources include a README listing the Lean declarations
and the commands for checking them, and a Python program for the
arithmetic in Section~\ref{example}.

\end{document}